\documentclass[leqno]{article}

\usepackage[english]{babel}

\usepackage[utf8]{inputenc}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{enumerate}
\usepackage{vmargin}
\usepackage[all]{xy}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{lmodern}
\usepackage{slashed}
\usepackage[colorlinks=true,linkcolor=blue,pagebackref=true,hyperfootnotes=false]{hyperref}

\setmarginsrb{3cm}{3cm}{3.5cm}{3cm}{0cm}{0cm}{1.5cm}{3cm}

\usepackage{comment}

\newlength{\dhatheight}

\newcommand{\Cbb}{\ensuremath{\mathbb{C}}}
\newcommand{\C}{\mathrm{C}}

\newcommand{\N}{\ensuremath{\mathbb{N}}}
\newcommand{\B}{\mathrm{B}}

\let\L\relax 
\newcommand{\L}{\mathrm{L}}

\newcommand{\PD}{\mathrm{PD}}

\newcommand{\M}{\mathrm{M}}

\newcommand{\diag}{\mathrm{diag}} 

\newcommand{\OH}{\mathrm{OH}}
\newcommand{\dist}{\mathrm{dist}}

\let\cal\relax
\newcommand{\cal}{\mathcal}

\newcommand{\Z}{\ensuremath{\mathbb{Z}}}

\let\S\relax 
\newcommand{\S}{\mathrm{S}}

\newcommand{\Id}{\mathrm{Id}}

\newcommand{\VN}{\mathrm{VN}}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\renewcommand{\leq}{\ensuremath{\leqslant}}
\renewcommand{\geq}{\ensuremath{\geqslant}}
\newcommand{\qed}{\hfill \vrule height6pt  width6pt depth0pt}
\newcommand{\bnorm}[1]{ \big\| #1  \big\|}

\newcommand{\Bgnorm}[1]{ \Bigg\| #1  \Bigg\|}
\newcommand{\norm}[1]{\left\Vert#1\right\Vert}

\newcommand{\co}{\colon}

\newcommand{\ot}{\otimes}
\newcommand{\ovl}{\overline}
\newcommand{\otvn}{\ovl\ot}

\newcommand{\op}{\mathrm{op}} 
\let\i\relax 
\newcommand{\i}{\mathrm{i}}

\newcommand{\ov}{\overset}

\newcommand{\epsi}{\varepsilon}
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}} 
\newcommand{\e}{\mathrm{e}} 
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}}

\DeclareMathOperator{\Tr}{Tr}

\let\Im\relax 
\DeclareMathOperator{\Im}{Im}

\newtheorem{thm}{Theorem}[section]

\newtheorem{prop}[thm]{Proposition}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}[thm]{Lemma}

\newtheorem{remark}[thm]{Remark}

\newenvironment{proof}[1][]{\noindent {\it Proof #1} : }{\hbox{~}\qed
\smallskip
}

\usepackage{tocloft}
\numberwithin{equation}{section}
\usepackage[nottoc,notlot,notlof]{tocbibind}

\let\OLDthebibliography\thebibliography
\renewcommand\thebibliography[1]{
  \OLDthebibliography{#1}
  \setlength{\parskip}{0pt}
  \setlength{\itemsep}{0pt plus 0.3ex}
}

\newcommand\reallywidehat[1]{\arraycolsep=0pt\relax
\begin{array}{c}
\stretchto{
  \scaleto{
    \scalerel*[\widthof{\ensuremath{#1}}]{\kern-.5pt\bigwedge\kern-.5pt}
    {\rule[-\textheight/2]{1ex}{\textheight}} 
  }{\textheight} 
}{0.5ex}\\           
#1\\                 
\rule{-1ex}{0ex}
\end{array}
}

\begin{document}
\selectlanguage{english}
\title{\bfseries{Complete isometries of the operator Hilbert space into noncommutative \texorpdfstring{$\mathrm{L}^p$}{Lp}-spaces}}
\date{}
\author{\bfseries{C\'edric Arhancet}}
\maketitle

\begin{abstract}
Let $1 < p < 2$. We prove that Pisier's operator Hilbert space $\OH$ embeds completely isometrically into the noncommutative $\L^p$-space of a $\sigma$-finite von Neumann algebra. We compute the norm on $\S^p_m(\OH_n)$ by solving two coupled equations in positive matrices. For the weighted circular models associated with the truncations of $t^{-1-\alpha}\d t$, where $\alpha \ov{\mathrm{def}}{=} \tfrac{2p}{p+2}$, we obtain a logarithmic asymptotic formula for the $p$th power of the norm. The remainder is bounded for each fixed tuple of coefficients, including singular tuples. We pass to a single ultrapower and recover the matrix norms on a $\sigma$-finite corner.
\end{abstract}
\makeatletter
 \renewcommand{\@makefntext}[1]{#1}
 \makeatother

{
  \hypersetup{linkcolor=blue}
 \tableofcontents
}

\section{Introduction}
\label{sec:Introduction}

The operator Hilbert space $\OH$ introduced by Pisier in the memoir \cite[Theorem 1.1 p.~12]{Pis96} is the unique operator space structure on the complex Hilbert space $\ell^2$ which is completely isometric to its conjugate dual via the canonical identification. Its embeddings into noncommutative $\L^p$-spaces have been studied intensively. Junge constructed in \cite[Theorem 3 p.~230]{Jun05} a completely isomorphic embedding of $\OH$ into the predual of a von Neumann algebra, by means of free probability, and Pisier proved in \cite{Pis04a} that such an algebra cannot be semifinite. For $1 \leq p < q \leq 2$, Xu proved in \cite[Theorems 5.4 and 5.6 pp.~13--14 of the preprint]{Xu06b} that the $q$-column space $\C_q$ and the $q$-row space $\mathrm{R}_q$ embed completely isomorphically into a noncommutative $\L^p$-space $\L^p(\cal{M})$, and that the von Neumann algebra $\cal{M}$ cannot be semifinite. Since $\C_2$ and $\mathrm{R}_2$ coincide completely isometrically with $\OH$, see \cite{Xu06b}, this gives a completely isomorphic embedding of $\OH$ into a noncommutative $\L^p$-space for any $1 \leq p < 2$, and it shows that the underlying von Neumann algebra of any such embedding is not semifinite. We refer to the work \cite{JuP10} of Junge and Parcet for the operator space embedding theory of noncommutative $\L^q$-spaces into noncommutative $\L^p$-spaces.

For $p = 1$, the complete isometry problem raised in \cite[remark following Corollary 7.16 p.~145]{Pis03} is treated in \cite[Theorem 1.1 p.~2]{Arh26b}. The construction in that preprint uses circular elements with weights distributed according to truncations of $t^{-\frac{5}{3}}\d t$. Our purpose is to determine the weights which yield a complete isometry when $1 < p < 2$.

\begin{thm}
\label{th-main-intro}
Let $1 < p < 2$. There exist a $\sigma$-finite von Neumann algebra $\cal{M}_p$ and a linear complete isometry $J \co \OH \to \L^p(\cal{M}_p)$.
\end{thm}

Here $\L^p(\cal{M}_p)$ is the noncommutative $\L^p$-space of Haagerup equipped with the operator space structure of Pisier, see Section \ref{sec:preliminaries}. By the result \cite[Theorem 5.6 p.~14 of the preprint]{Xu06b} of Xu recalled above, the von Neumann algebra $\cal{M}_p$ of Theorem \ref{th-main-intro} cannot be semifinite. Our construction gives $\cal{M}_p$ as a $\sigma$-finite corner of the ultrapower, in the sense of Raynaud \cite{Ray02}, of a semifinite von Neumann algebra, see Theorem \ref{th-main}.

\paragraph{The two norm computations}
Fix $1 < p < 2$ and put
\begin{equation}
\label{parameters}
r \ov{\mathrm{def}}{=} \frac{p}{2},
\quad
\alpha \ov{\mathrm{def}}{=} \frac{2p}{p+2},
\quad
\delta \ov{\mathrm{def}}{=} 1-\alpha,
\quad
\theta \ov{\mathrm{def}}{=} 2-\alpha.
\end{equation}
Let $m,n \geq 1$ be integers. For any $n$-tuple $x = (x_1,\ldots,x_n)$ of matrices of $\M_m$, consider the completely positive maps $\Phi_x,\Phi_x^* \co \M_m \to \M_m$ defined by
\begin{equation}
\label{def-Phi-intro}
\Phi_x(b)
\ov{\mathrm{def}}{=} \sum_{k = 1}^n x_kbx_k^*
\quad \text{and} \quad
\Phi_x^*(b)
 \ov{\mathrm{def}}{=} \sum_{k = 1}^n x_k^*bx_k, \quad b \in \M_m.
\end{equation}
The first step consists in showing in Theorem \ref{th-norm-Sp-OH} that if the matrices $\Phi_x(1)$ and $\Phi_x^*(1)$ are invertible then the system of matrix equations
\begin{equation}
\label{system-intro}
P = \Phi_x\big(Q^{-\delta}\big),
\quad
Q = \Phi_x^*\big(P^{-\delta}\big)
\end{equation}
admits a unique solution $(P,Q)$ in positive definite matrices, and that
$$
\Bgnorm{\sum_{k = 1}^n x_k \ot e_k}_{\S^p_m(\OH_n)}^p
=\Tr\big(P^\alpha\big)
=\Tr\big(Q^\alpha\big).
$$
The case $p = 1$ of this norm formula is \cite[Theorem 3.2 pp.~9--10]{Arh26b}. For $p > 1$, the lower estimate involves a second pair of factors with exponent $\tfrac{1}{p'}$. We give a norming functional which works for all factorizations of the same matrix.

For the other computation we use the weighted circular model of \cite[Definition 4.1 and Lemma 4.2 p.~11]{Arh26b}. The resolvent computation in \cite[Proposition 4.4 pp.~12--15]{Arh26b} is independent of $p$. We use its specialization to the truncated measures, directly from the operator-valued Cauchy transform. In the notation of \cite[Remark 4.6 p.~16]{Arh26b}, a power law of parameter $\alpha$ gives rise to a profile proportional to $s^{-\frac{\alpha}{2-\alpha}}$. Since the weight in the integral for the $p$th power of the norm is $s^{\frac{p}{2}-1}$, the logarithmic regime requires
$$
\frac{\alpha}{2-\alpha} = \frac{p}{2}.
$$
It remains to identify the coefficient of the logarithm with the matrix norm and to estimate the errors at both ends of the interval. We do this in Section \ref{sec:asymptotics}. A compression of selfadjoint block matrices then allows us to remove both invertibility assumptions from the estimate of the remainder.

In Section \ref{sec:main}, we use Raynaud's bimodule isometry for a Banach space ultrapower. A single countable family of matrix units allows us to work in a $\sigma$-finite corner at every matrix level. We do not need an identification of ultrapowers as operator spaces.

\section{Preliminaries}
\label{sec:preliminaries}
\subsection{Vector-valued Schatten spaces}
\label{subsec:Schatten}

For background on operator spaces we refer to \cite{Pis03}. Suppose that $1 \leq p < \infty$. We denote by $\M_m$ the algebra of complex $m \times m$ matrices with matrix units $e_{ij}$, by $\S^p_m$ the Schatten class with norm $\norm{A}_{\S^p_m} \ov{\mathrm{def}}{=} \Tr(|A|^p)^{\frac{1}{p}}$ for the unnormalized trace $\Tr$, and by $\PD_m$ the set of positive definite matrices. We write $X > 0$ for $X \in \PD_m$ and use the order of selfadjoint matrices. We denote the extreme eigenvalues by $\lambda_{\min}$ and $\lambda_{\max}$.

Let $E$ be an operator space and $m \geq 1$ an integer. Following Pisier \cite{Pis98}, we denote by $\S^p_m(E)$ the vector-valued Schatten space, whose elements are identified with matrices $[u_{ij}]$ with entries in $E$. If $a,b \in \M_m$ and $v = [v_{ij}] \in \M_m(E)$, we denote by $a \cdot v \cdot b$ the matrix product. We will use the following facts.
\begin{enumerate}
\item By \cite[Theorem 1.5 p.~21]{Pis98}, for any $u \in \S^p_m(E)$ we have
\begin{equation}
\label{Pisier-factorization}
\norm{u}_{\S^p_m(E)}
=\inf\big\{\norm{a}_{\S^{2p}_m}\norm{v}_{\M_m(E)}\norm{b}_{\S^{2p}_m} : u = a \cdot v \cdot b,  a,b \in \M_m,  v \in \M_m(E)\big\}.
\end{equation}

\item By \cite[Lemma 1.7 p.~23]{Pis98}, for any $y \in \M_m(E)$ we have
\begin{equation}
\label{sandwich}
\norm{y}_{\M_m(E)}
=\sup\big\{\norm{a \cdot y \cdot b}_{\S^p_m(E)} : a,b \in \M_m, \norm{a}_{\S^{2p}_m} \leq 1, \norm{b}_{\S^{2p}_m} \leq 1\big\}.
\end{equation}
Consequently, if $u \co E \to F$ is a linear map between operator spaces such that $\Id_{\S^p_m} \ot u \co \S^p_m(E) \to \S^p_m(F)$ is an isometry for any integer $m \geq 1$, then $u$ is a complete isometry. Indeed, for any $y \in \M_m(E)$ and any $a,b \in \M_m$, we have $(\Id_{\S^p_m} \ot u)(a \cdot y \cdot b) = a \cdot (\Id_{\M_m} \ot u)(y) \cdot b$, and \eqref{sandwich} applied in $E$ and in $F$ gives $\norm{(\Id_{\M_m} \ot u)(y)}_{\M_m(F)} = \norm{y}_{\M_m(E)}$.

\item By \cite[Corollary 1.4 pp.~19--20 and (1.5) p.~20]{Pis98} with $p_0 = \infty$ and $p_1 = 1$, and its version for $m \times m$ matrices, which follows since $\S^p_m(E)$ is completely contractively complemented in the infinite-dimensional space $\S^p(E)$ of \cite{Pis98} by compression, compatibly with interpolation, see also \cite[p.~188]{RaX03}, if $(E_0,E_1)$ is a compatible couple of operator spaces and $0 < \vartheta < 1$, then for any integer $m \geq 1$ we have completely isometrically
\begin{equation}
\label{interpolation-Schatten}
\S^{p_\vartheta}_m\big((E_0,E_1)_\vartheta\big)
=\big(\M_m(E_0),\S^1_m(E_1)\big)_\vartheta,
\quad \text{where }
\frac{1}{p_\vartheta} \ov{\mathrm{def}}{=} \vartheta.
\end{equation}
\end{enumerate}
We use the parallel duality
\begin{equation}
\label{parallel-duality}
\la [y_{ij}],[\varphi_{ij}] \ra_{\M_m(F),\S^1_m(F^*)}
= \sum_{i,j = 1}^m \varphi_{ij}(y_{ij}).
\end{equation}
With this convention, the canonical identifications $\M_m(F)^* = \S^1_m(F^*)$ and $\S^1_m(E)^* = \M_m(E^*)$ are isometric. This is the convention of \cite[Section 1]{Pis98}, see \cite[Remark 7.13 p.~140]{Pis03}. In the proof of \cite[Lemma 1.7 p.~23]{Pis98} the indices in the pairing are reversed. With \eqref{parallel-duality} one has $\la y,a\cdot z\cdot b\ra = \la a^{\mathsf T}\cdot y\cdot b^{\mathsf T},z\ra$. The supremum in \eqref{sandwich} is unchanged since transposition preserves both scalar Schatten balls.

\subsection{Noncommutative \texorpdfstring{$\L^p$}{Lp}-spaces}
\label{subsec:Haagerup}

We use the Haagerup spaces of a von Neumann algebra $\cal{M}$. We recall from \cite[pp.~152--154]{RaX03} that $\L^1(\cal{M})$ identifies with $\cal{M}_*$ as an ordered bimodule via $\varphi \mapsto h_\varphi$. For any $h \in \L^p(\cal{M})$, its polar partial isometry and support projections belong to $\cal{M}$, and $\norm{h}_p^p = \Tr(|h|^p)$, where $\Tr(h_\varphi) = \varphi(1)$. For any $a,b \in \cal{M}$, H\"older's inequality gives
\begin{equation}
\label{Holder}
\norm{ahb}_p \leq \norm{a}\norm{h}_p\norm{b}.
\end{equation}
For any projection $e \in \cal{M}$, we use the isometric bimodule identification
\begin{equation}
\label{corner}
\iota_e \co \L^p(e\cal{M}e) \to e\L^p(\cal{M})e
\end{equation}
of \cite[Fact 1.4 p.~155]{RaX03}. Moreover, the left and right supports $l(h)$ and $r(h)$ of each $h \in \L^p(\cal{M})$ are $\sigma$-finite by \cite[Remark 3.2 p.~2137]{HJX10}. The supremum of countably many $\sigma$-finite projections is $\sigma$-finite. Indeed, choose normal positive functionals $\varphi_j$ of norm at most one with these supports, using zero for the zero projection. The support of $\sum_{j\geq 1}2^{-j}\varphi_j$ is their supremum since a projection is annihilated by this sum if and only if it is annihilated by every summand.

\paragraph{The matrix convention}
We equip $\L^1(\cal{M})$ with the operator space structure of $(\cal{M}^{\op})_*$ as in \cite[p.~188]{RaX03}. We use the algebraic identification of $\L^p(\M_m\otvn\cal{M})$ with matrices whose entries belong to $\L^p(\cal{M})$ from the same reference. Products use matrix multiplication. Indeed, the crossed product for the tensor product of the matrix trace with a weight is the matrix amplification of the crossed product for that weight, with the dual action acting entrywise. At $p = 1$ the isometry $\S^1_m(\L^1(\cal{M})) = \L^1(\M_m\otvn\cal{M})$ is entrywise by \cite[p.~188]{RaX03}. More explicitly, $[b_{ij}^{\op}]$ corresponds to $[b_{ji}]^{\op}$, so that the parallel pairing $\sum_{ij} h_{ij}(b_{ij})$ becomes $\sum_{ij} h_{ij}(a_{ji})$ in the original coordinates $a_{ij} \ov{\mathrm{def}}{=} b_{ji}$.

Suppose that $\cal{M}$ is $\sigma$-finite and $1 < p < \infty$. Let $\varphi$ be a faithful normal positive functional on $\cal{M}$ and $D \ov{\mathrm{def}}{=} h_\varphi$. The map $j_\varphi \co \cal{M} \to \L^1(\cal{M})$, $y \mapsto D^{\frac{1}{2}}yD^{\frac{1}{2}}$ is injective and contractive up to the constant $\varphi(1)$, and it makes $(\cal{M},\L^1(\cal{M}))$ a compatible couple of operator spaces. By Kosaki's theorem \cite[Theorem 9.1 pp.~57--58]{Kos84} with the symmetric embedding, the complex interpolation space $(\cal{M},\L^1(\cal{M}))_{\frac{1}{p}}$ is equal with equal norms to the subspace $\{D^{\frac{1}{2p'}}kD^{\frac{1}{2p'}} : k \in \L^p(\cal{M})\}$ of $\L^1(\cal{M})$ equipped with the norm $\norm{D^{\frac{1}{2p'}}kD^{\frac{1}{2p'}}} \ov{\mathrm{def}}{=} \norm{k}_p$, where $\frac{1}{p}+\frac{1}{p'} = 1$. Kosaki states this result for a faithful normal state. The case of a positive functional $\varphi = \mu\varphi_0$ with $\mu > 0$ and $\varphi_0$ a state follows, since replacing $j_{\varphi_0}$ by $j_\varphi = \mu j_{\varphi_0}$ multiplies the norm of the endpoint $\cal{M}$ by $\mu^{-1}$, hence the interpolation norm by $\mu^{-\frac{1}{p'}}$, while $D^{\frac{1}{2p'}}kD^{\frac{1}{2p'}} = \mu^{\frac{1}{p'}}D_0^{\frac{1}{2p'}}kD_0^{\frac{1}{2p'}}$. We equip $\L^p(\cal{M})$ with the operator space structure transported from $(\cal{M},\L^1(\cal{M}))_{\frac{1}{p}}$. By the following proposition, the resulting matrix norms on the spaces $\S^p_m(\L^p(\cal{M}))$ do not depend on $\varphi$, and they coincide with the norms of $\L^p(\M_m \otvn \cal{M})$ given by the natural operator space structure of \cite[p.~188]{RaX03}, which extends the structure of \cite[Chapter 7]{Pis03} for semifinite von Neumann algebras. The identity \eqref{Fubini} below is stated in \cite[p.~188]{RaX03} for an arbitrary von Neumann algebra. We include the proof in the $\sigma$-finite case, which is the only case used in this paper.

\begin{prop}
\label{prop-Fubini}
Let $\cal{M}$ be a $\sigma$-finite von Neumann algebra, let $1 \leq p < \infty$ and let $m \geq 1$ be an integer. For any $y_{ij} \in \L^p(\cal{M})$, $1 \leq i,j \leq m$, we have
\begin{equation}
\label{Fubini}
\norm{[y_{ij}]}_{\S^p_m(\L^p(\cal{M}))}
=\Bgnorm{\sum_{i,j = 1}^m e_{ij} \ot y_{ij}}_{\L^p(\M_m \otvn \cal{M})}.
\end{equation}
\end{prop}

\begin{proof}
The case $p = 1$ was recalled above. Suppose that $1 < p < \infty$. Let $\varphi$ and $D$ be as above. The faithful normal positive functional $\Tr \ot \varphi$ on $\M_m \otvn \cal{M}$ has density $\sum_{i} e_{ii} \ot D$ under the identification of the case $p = 1$. Hence the symmetric embedding $j_{\Tr \ot \varphi}$ is given by $[y_{ij}] \mapsto [D^{\frac{1}{2}}y_{ij}D^{\frac{1}{2}}]$, that is by the entrywise application of $j_\varphi$. Consequently, the entrywise identifications $\M_m(\cal{M}) = \M_m \otvn \cal{M}$ and $\S^1_m(\L^1(\cal{M})) = \L^1(\M_m \otvn \cal{M})$ define an isometric isomorphism between the compatible couples $(\M_m(\cal{M}),\S^1_m(\L^1(\cal{M})))$ and $(\M_m \otvn \cal{M},\L^1(\M_m \otvn \cal{M}))$. By \eqref{interpolation-Schatten} with $\vartheta = \frac{1}{p}$, the space $\S^p_m(\L^p(\cal{M}))$ is the interpolation space of the first couple. By Kosaki's theorem applied to the $\sigma$-finite von Neumann algebra $\M_m \otvn \cal{M}$ and to $\Tr \ot \varphi$, the interpolation space of the second couple is $\L^p(\M_m \otvn \cal{M})$, realized as $\{(1 \ot D)^{\frac{1}{2p'}}k(1 \ot D)^{\frac{1}{2p'}}\}$. Since $(1 \ot D)^{\frac{1}{2p'}}\big[\sum_{i,j} e_{ij} \ot y_{ij}\big](1 \ot D)^{\frac{1}{2p'}} = \sum_{i,j} e_{ij} \ot D^{\frac{1}{2p'}}y_{ij}D^{\frac{1}{2p'}}$, we obtain \eqref{Fubini}.
\end{proof}

\subsection{The operator Hilbert space}
\label{subsec:OH}

Let $K$ be a set. We denote by $\OH(K)$ the operator Hilbert space. We use the notations $\OH_n \ov{\mathrm{def}}{=} \OH(\{1,\ldots,n\})$ and $\OH \ov{\mathrm{def}}{=} \OH(\N)$. If $(e_k)_{k \in K}$ is an orthonormal basis of $\OH(K)$, then for any Hilbert space $H$ and any finitely supported family $(x_k)$ of $\B(H)$ we have by \cite[Theorem 1.1 p.~12]{Pis96}
\begin{equation}
\label{OH-formula}
\Bgnorm{\sum_{k} x_k \ot e_k}_{\B(H) \ot_{\min} \OH(K)}
=\Bgnorm{\sum_{k} x_k \ot \ovl{x_k}}_{\B(H) \ot_{\min} \ovl{\B(H)}}^{\frac{1}{2}}.
\end{equation}
Any bounded linear map between operator Hilbert spaces has cb-norm equal to its norm \cite[Proposition 7.2 p.~127]{Pis03}. In particular, the inclusion of $\OH_n$ in $\OH$ given by the first $n$ vectors of the basis is a complete isometry.

For any integers $m,n \geq 1$ and any $n$-tuple $x = (x_1,\ldots,x_n)$ of matrices of $\M_m$, we consider the linear maps $\Phi_x,\Phi_x^* \co \M_m \to \M_m$ defined in \eqref{def-Phi-intro}. These maps are completely positive, and $\Phi_x^*$ is the adjoint of $\Phi_x$ for the inner product $\la a,b \ra_{\S^2_m} \ov{\mathrm{def}}{=} \Tr(b^*a)$ of the Hilbert space $\S^2_m$. If $\Phi_x(1)$ is invertible then for any $X \in \PD_m$ we have $\Phi_x(X) \geq \lambda_{\min}(X)\Phi_x(1)$, hence $\Phi_x(X) \in \PD_m$. The same observation holds for $\Phi_x^*$. We let
\begin{equation}
\label{def-Gmn}
\cal{G}_{m,n} \ov{\mathrm{def}}{=} \big\{x \in (\M_m)^n : \Phi_x(1) \text{ and } \Phi_x^*(1) \text{ are invertible}\big\}.
\end{equation}
This set is dense in $(\M_m)^n$. Indeed, it contains all the $n$-tuples $x$ such that $x_1$ is invertible, since $\Phi_x(1) \geq x_1x_1^*$ and $\Phi_x^*(1) \geq x_1^*x_1$, and for any $x_1 \in \M_m$ the matrix $x_1+\mu 1$ is invertible for all but finitely many $\mu \in \Cbb$. For $1 \leq p < \infty$, we let
\begin{equation}
\label{def-N}
\mathrm{N}_p(x)
\ov{\mathrm{def}}{=} \Bgnorm{\sum_{k = 1}^n x_k \ot e_k}_{\S^p_m(\OH_n)}.
\end{equation}
This is a norm on the finite-dimensional space $(\M_m)^n$.
We call the elements of $\cal{G}_{m,n}$ regular. For $y \in (\M_m)^n$, Pisier's formula \eqref{OH-formula} gives
\begin{equation}
\label{norm-Mm-OH}
\Bgnorm{\sum_{k = 1}^n y_k \ot e_k}_{\M_m(\OH_n)}
=\norm{\Phi_y}_{\S^2_m \to \S^2_m}^{\frac{1}{2}}.
\end{equation}
by the unitary identification $\xi \ot \ovl{\eta} \mapsto \xi\eta^*$ of $\Cbb^m\ot_2\ovl{\Cbb^m}$ with $\S^2_m$, see also \cite[Lemma 2.1 p.~6]{Arh26b}. We need a mixed estimate. For two tuples $w,v$, put $\Psi_{w,v}(\beta) \ov{\mathrm{def}}{=} \sum_k w_k\beta v_k^*$. Then
\begin{equation}
\label{mixed-bound}
\norm{\Psi_{w,v}}_{\S^2_m \to \S^2_m}
\leq \norm{\Phi_w}_{\S^2_m \to \S^2_m}^{\frac{1}{2}}\norm{\Phi_v}_{\S^2_m \to \S^2_m}^{\frac{1}{2}}.
\end{equation}
Indeed, by homogeneity we can suppose that both norms on the right-hand side are equal to $1$, the case where one of them vanishes being trivial since then $w = 0$ or $v = 0$. Consider the $n$-tuple $g$ of $\M_{2m} = \M_2(\M_m)$ defined by $g_k \ov{\mathrm{def}}{=} e_{11} \ot w_k+e_{22} \ot v_k$. By Ruan's direct sum axiom \cite[p.~20]{EfR00} and \eqref{norm-Mm-OH}, the norm of the element $\sum_k g_k \ot e_k$ of $\M_{2m}(\OH_n)$ is the maximum of the norms of $\sum_k w_k \ot e_k$ and $\sum_k v_k \ot e_k$, that is $1$. By \eqref{norm-Mm-OH}, we infer that $\norm{\Phi_g}_{\S^2_{2m} \to \S^2_{2m}} = 1$. Since $\Phi_g(e_{12} \ot \beta) = e_{12} \ot \Psi_{w,v}(\beta)$ and since the map $\beta \mapsto e_{12} \ot \beta$ is an isometry from $\S^2_m$ into $\S^2_{2m}$, we obtain \eqref{mixed-bound}.

\section{The norm of the space \texorpdfstring{$\S^p_m(\OH_n)$}{Sp(OHn)} as a fixed point}
\label{sec:norm-Sp-OH}

Throughout the rest of the paper, we fix $1 < p < 2$ and we use the parameters $r,\alpha,\delta,\theta$ of \eqref{parameters}. Note that
\begin{equation}
\label{relations-parameters}
\begin{gathered}
\frac{2}{3} < \alpha < 1,
\quad
0 < \delta < \frac{1}{3},
\quad
\theta = 1+\delta,
\quad
\theta r = \alpha,
\quad
\theta(1-r) = 2\delta, \\
\alpha\Big(1-\frac{2}{p}\Big) = -2\delta
\quad \text{and} \quad
\alpha\Big(1+\frac{2}{p}\Big) = 2.
\end{gathered}
\end{equation}
Indeed, $\alpha(p+2) = 2p$ gives $\theta r = \frac{(2-\alpha)p}{2} = \alpha$, then $\theta(1-r) = \theta-\alpha = 2-2\alpha = 2\delta$, and $\alpha(1 \pm \frac{2}{p}) = \frac{2(p \pm 2)}{p+2}$. We denote by $p' \ov{\mathrm{def}}{=} \frac{p}{p-1}$ the conjugate exponent of $p$.

The following system uses the contraction argument of \cite[Proposition 3.1 p.~9 and Remark 4.6 p.~16]{Arh26b}. We record the comparison argument since the contraction ratio will also enter the truncation estimate.
\begin{prop}
\label{prop-pure-system}
Let $m,n \geq 1$ be integers, let $x \in \cal{G}_{m,n}$ and let $\gamma > 0$. The system
\begin{equation}
\label{pure-system}
P = \gamma\Phi_x\big(Q^{-\delta}\big),
\quad
Q = \gamma\Phi_x^*\big(P^{-\delta}\big)
\end{equation}
admits a unique solution $(P,Q)$ in $\PD_m \times \PD_m$. Moreover, this solution satisfies $\Tr(P^\alpha) = \Tr(Q^\alpha)$.
\end{prop}

\begin{proof}
For $U,V \in \PD_m$ let $\dist(U,V)$ be the least $h \geq 0$ such that $\e^{-h}U \leq V \leq \e^h U$. This is Thompson's metric. The triangle inequality follows by multiplication of the comparison constants. A Cauchy sequence eventually lies in an interval $[a1,b1]$ with $0 < a < b$. There it is Cauchy in operator norm by the defining inequalities. Its norm limit belongs to the interval and the inequalities pass to the limit. Hence the metric is complete. On pairs we use the maximum distance $\dist_2$.

Positive linear maps preserving positive definiteness do not increase the distance. Moreover, the function $U \mapsto U^{-\delta}$ reverses order by the integral representation
$$
 U^{-\delta} =
 \bigg(\int_0^\infty \frac{t^{-\alpha}}{1+t}\d t\bigg)^{-1}
 \int_0^\infty t^{-\alpha}(1+tU)^{-1}\d t,
$$
which follows by diagonalization and substitution. Together with homogeneity, this gives Lipschitz constant $\delta$. Hence the right hand side of \eqref{pure-system} is a contraction of ratio $\delta < 1$. Its iterates converge to a unique fixed point by the geometric series estimate. Since $1-\delta = \alpha$, we have
\begin{align*}
\Tr\big(P^\alpha\big)
&=\Tr\big(P^{-\delta}P\big)
\ov{\eqref{pure-system}}{=} \gamma\Tr\big(P^{-\delta}\Phi_x(Q^{-\delta})\big) \\
&=\gamma\Tr\big(\Phi_x^*(P^{-\delta})Q^{-\delta}\big)
\ov{\eqref{pure-system}}{=} \Tr\big(QQ^{-\delta}\big)
=\Tr\big(Q^\alpha\big).
\end{align*}
\end{proof}
The following result is the first main ingredient of the paper.

\begin{thm}
\label{th-norm-Sp-OH}
Let $m,n \geq 1$ be integers and let $x = (x_1,\ldots,x_n) \in (\M_m)^n$.
\begin{enumerate}
\item Suppose that there exist $A,B \in \PD_m$ with $\Tr(A^2) = \Tr(B^2) = 1$ and $T > 0$ such that
\begin{equation}
\label{stationary}
\Phi_x\big(B^{1-\frac{2}{p}}\big) = T^2A^{1+\frac{2}{p}}
\quad \text{and} \quad
\Phi_x^*\big(A^{1-\frac{2}{p}}\big) = T^2B^{1+\frac{2}{p}}.
\end{equation}
Then $\mathrm{N}_p(x) = T$.

\item Suppose that $x \in \cal{G}_{m,n}$ and let $\gamma > 0$. If $(P,Q)$ is the solution of \eqref{pure-system}, then
\begin{equation}
\label{N-via-Q}
\Tr\big(P^\alpha\big)
=\Tr\big(Q^\alpha\big)
=\gamma^r\mathrm{N}_p(x)^p.
\end{equation}
\end{enumerate}
\end{thm}

\begin{proof}
1. We first show that $\mathrm{N}_p(x) \leq T$. Consider the $n$-tuple $v = (v_1,\ldots,v_n)$ defined by
\begin{equation}
\label{def-v}
v_k \ov{\mathrm{def}}{=} T^{-1}A^{-\frac{1}{p}}x_kB^{-\frac{1}{p}}.
\end{equation}
We have
$$
\Phi_v(B)
\ov{\eqref{def-Phi-intro}}{=} T^{-2}\sum_{k = 1}^n A^{-\frac{1}{p}}x_kB^{-\frac{1}{p}}BB^{-\frac{1}{p}}x_k^*A^{-\frac{1}{p}}
=T^{-2}A^{-\frac{1}{p}}\Phi_x\big(B^{1-\frac{2}{p}}\big)A^{-\frac{1}{p}}
\ov{\eqref{stationary}}{=} A
$$
and in the same way $\Phi_v^*(A) = B$. Hence $\Phi_v^*\Phi_v(B) = B$. The map $\Phi_v^*\Phi_v$ preserves order and is positive semidefinite on $\S^2_m$. For each selfadjoint $Y$ there is some $b > 0$ with $-bB \leq Y \leq bB$. All iterates of $Y$ satisfy these same bounds. Applying this to the real and imaginary parts of an eigenvector excludes eigenvalues greater than one, as in \cite[Lemma 2.2 pp.~6--7]{Arh26b}. Thus $\norm{\Phi_v}_{\S^2_m \to \S^2_m} = 1$ and \eqref{norm-Mm-OH} gives
\begin{equation}
\label{norm-v}
\Bgnorm{\sum_{k = 1}^n v_k \ot e_k}_{\M_m(\OH_n)} = 1.
\end{equation}
The element $u \ov{\mathrm{def}}{=} \sum_{k = 1}^n x_k \ot e_k$ of $\S^p_m(\OH_n)$ is equal to $A^{\frac{1}{p}} \cdot (T\sum_{k = 1}^n v_k \ot e_k) \cdot B^{\frac{1}{p}}$ by \eqref{def-v}. Since $\norm{A^{\frac{1}{p}}}_{\S^{2p}_m} = \Tr(A^2)^{\frac{1}{2p}} = 1$ and $\norm{B^{\frac{1}{p}}}_{\S^{2p}_m} = 1$, the factorization \eqref{Pisier-factorization} and \eqref{norm-v} give $\mathrm{N}_p(x) \leq T$.

Now, we turn to the inequality $\mathrm{N}_p(x) \geq T$. Consider the $n$-tuple $z=(z_1,\ldots,z_n)$ defined by $z_k \ov{\mathrm{def}}{=} A^{\frac{1}{p'}}v_kB^{\frac{1}{p'}}$. Using $A^{\frac{1}{p'}}A^{\frac{1}{p}} = A$ and $B^{\frac{1}{p}}B^{\frac{1}{p'}} = B$, we obtain
\begin{equation}
\label{pairing-T}
\sum_{k = 1}^n \Tr(x_kz_k^*)
\ov{\eqref{def-v}}{=} T\sum_{k = 1}^n \Tr\big(A^{\frac{1}{p}}v_kB^{\frac{1}{p}}B^{\frac{1}{p'}}v_k^*A^{\frac{1}{p'}}\big)
=T\Tr\big(A\Phi_v(B)\big)
=T\Tr\big(A^2\big)
=T.
\end{equation}
Let $a,b \in \M_m$ and let $w = (w_1,\ldots,w_n) \in (\M_m)^n$ such that $x_k = aw_kb$ for any $k$, that is $u = a \cdot (\sum_k w_k \ot e_k) \cdot b$. With the notation of \eqref{mixed-bound}, we have
$$
\sum_{k = 1}^n \Tr(x_kz_k^*)
=\sum_{k = 1}^n \Tr\big(aw_kbB^{\frac{1}{p'}}v_k^*A^{\frac{1}{p'}}\big)
=\Tr\Big(A^{\frac{1}{p'}}a\Psi_{w,v}\big(bB^{\frac{1}{p'}}\big)\Big).
$$
By the Cauchy-Schwarz inequality in $\S^2_m$, the estimate \eqref{mixed-bound}, \eqref{norm-Mm-OH} and \eqref{norm-v}, we deduce that
$$
\bigg|\sum_{k = 1}^n \Tr(x_kz_k^*)\bigg|
\leq \bnorm{A^{\frac{1}{p'}}a}_{\S^2_m}\Bgnorm{\sum_{k = 1}^n w_k \ot e_k}_{\M_m(\OH_n)}\bnorm{bB^{\frac{1}{p'}}}_{\S^2_m}.
$$
Since $\frac{1}{2} = \frac{1}{2p'}+\frac{1}{2p}$, the H\"older inequality gives
$$
\bnorm{A^{\frac{1}{p'}}a}_{\S^2_m}
\leq \bnorm{A^{\frac{1}{p'}}}_{\S^{2p'}_m}\norm{a}_{\S^{2p}_m}
= \Tr\big(A^2\big)^{\frac{1}{2p'}}\norm{a}_{\S^{2p}_m}
= \norm{a}_{\S^{2p}_m},
$$
and in the same way $\norm{bB^{\frac{1}{p'}}}_{\S^2_m} \leq \norm{b}_{\S^{2p}_m}$. With \eqref{pairing-T}, we obtain
$$
T
\leq \norm{a}_{\S^{2p}_m}\Bgnorm{\sum_{k = 1}^n w_k \ot e_k}_{\M_m(\OH_n)}\norm{b}_{\S^{2p}_m}.
$$
Taking the infimum over all such factorizations, \eqref{Pisier-factorization} gives $T \leq \mathrm{N}_p(x)$.

2. Let $\nu \ov{\mathrm{def}}{=} \Tr(P^\alpha) = \Tr(Q^\alpha)$, see Proposition \ref{prop-pure-system}, and put
$$
A \ov{\mathrm{def}}{=} \nu^{-\frac{1}{2}}P^{\frac{\alpha}{2}},
\quad
B \ov{\mathrm{def}}{=}\nu^{-\frac{1}{2}}Q^{\frac{\alpha}{2}}
\quad \text{and} \quad
T \ov{\mathrm{def}}{=} \gamma^{-\frac{1}{2}}\nu^{\frac{1}{p}}.
$$
These matrices belong to $\PD_m$ and satisfy $\Tr(A^2) = \Tr(B^2) = 1$. Since $\frac{\alpha}{2}(1-\frac{2}{p}) = -\delta$ and $\frac{\alpha}{2}(1+\frac{2}{p}) = 1$ by \eqref{relations-parameters}, we have
$$
\Phi_x\big(B^{1-\frac{2}{p}}\big)
=\nu^{\frac{1}{p}-\frac{1}{2}}\Phi_x\big(Q^{-\delta}\big)
\ov{\eqref{pure-system}}{=} \gamma^{-1}\nu^{\frac{1}{p}-\frac{1}{2}}P
=\gamma^{-1}\nu^{\frac{2}{p}}\nu^{-\frac{1}{2}-\frac{1}{p}}P
=T^2A^{1+\frac{2}{p}}
$$
and in the same way $\Phi_x^*(A^{1-\frac{2}{p}}) = \gamma^{-1}\nu^{\frac{1}{p}-\frac{1}{2}}Q = T^2B^{1+\frac{2}{p}}$. By the first part, we obtain $\mathrm{N}_p(x) = T = \gamma^{-\frac{1}{2}}\nu^{\frac{1}{p}}$, that is $\nu = \gamma^{\frac{p}{2}}\mathrm{N}_p(x)^p = \gamma^r\mathrm{N}_p(x)^p$.
\end{proof}

\begin{cor}
\label{cor-transposition}
Let $m,n \geq 1$ be integers. For any $x \in (\M_m)^n$, we have $\mathrm{N}_p(x^{\mathsf T}) = \mathrm{N}_p(x)$, where $x^{\mathsf T} \ov{\mathrm{def}}{=} (x_1^{\mathsf T},\ldots,x_n^{\mathsf T})$.
\end{cor}

\begin{proof}
Suppose first that $x \in \cal{G}_{m,n}$ and let $(P,Q)$ be the solution of \eqref{pure-system} with $\gamma = 1$. For any $b \in \M_m$, we have $\Phi_{x^{\mathsf T}}(b) = \sum_k x_k^{\mathsf T}b\ovl{x_k} = (\sum_k x_k^*b^{\mathsf T}x_k)^{\mathsf T} = \Phi_x^*(b^{\mathsf T})^{\mathsf T}$ and in the same way $\Phi_{x^{\mathsf T}}^*(b) = \Phi_x(b^{\mathsf T})^{\mathsf T}$. In particular $x^{\mathsf T} \in \cal{G}_{m,n}$. Since $(X^{\mathsf T})^{-\delta} = (X^{-\delta})^{\mathsf T}$ for $X \in \PD_m$, the pair $(Q^{\mathsf T},P^{\mathsf T})$ belongs to $\PD_m \times \PD_m$ and satisfies
$$
\Phi_{x^{\mathsf T}}\big((P^{\mathsf T})^{-\delta}\big)
=\Phi_x^*\big(P^{-\delta}\big)^{\mathsf T}
\ov{\eqref{pure-system}}{=} Q^{\mathsf T}
\quad \text{and} \quad
\Phi_{x^{\mathsf T}}^*\big((Q^{\mathsf T})^{-\delta}\big)
=\Phi_x\big(Q^{-\delta}\big)^{\mathsf T}
\ov{\eqref{pure-system}}{=} P^{\mathsf T}.
$$
By uniqueness in Proposition \ref{prop-pure-system}, it is the solution of \eqref{pure-system} for $x^{\mathsf T}$. Hence \eqref{N-via-Q} gives $\mathrm{N}_p(x^{\mathsf T})^p = \Tr((Q^{\mathsf T})^\alpha) = \Tr(Q^\alpha) = \mathrm{N}_p(x)^p$. The general case follows by density of $\cal{G}_{m,n}$, since the map $x \mapsto x^{\mathsf T}$ preserves $\cal{G}_{m,n}$ and is continuous, and $\mathrm{N}_p$ is continuous.
\end{proof}

\begin{remark} \normalfont
\label{rem-norm-Sp-OH}
\begin{enumerate}
\item If $n = 1$ then $\S^p_m(\OH_1) = \S^p_m$ and Theorem \ref{th-norm-Sp-OH} recovers the Schatten norm. Indeed, if $x_1 = U\diag(s_1,\ldots,s_m)V^*$ is a singular value decomposition with $s_i > 0$, the solution of \eqref{pure-system} with $\gamma = 1$ is $P = U\diag(s_i^{\frac{2}{\theta}})U^*$, $Q = V\diag(s_i^{\frac{2}{\theta}})V^*$, since $s_i^2s_i^{-\frac{2\delta}{\theta}} = s_i^{\frac{2}{\theta}}$, and $\Tr(P^\alpha) = \sum_i s_i^{\frac{2\alpha}{\theta}} = \sum_i s_i^p$ by \eqref{relations-parameters}.
\item Suppose that $\Phi_x(1) = \Phi_x^*(1) = g 1$ for some $g > 0$, for example if $x_1,\ldots,x_n$ are unitaries, in which case $g = n$. Then $A = B = m^{-\frac{1}{2}}1$ satisfy \eqref{stationary} with $T = m^{\frac{1}{p}}g^{\frac{1}{2}}$, hence $\mathrm{N}_p(x) = m^{\frac{1}{p}}g^{\frac{1}{2}}$.
\end{enumerate}
\end{remark}

\section{The Mellin integral for the weighted circular model}
\label{sec:models}

We use the model of \cite[Definition 4.1 p.~11]{Arh26b} only for the measures
\begin{equation}
\label{def-sigma-eps}
 \d\sigma_\epsi(t) \ov{\mathrm{def}}{=} 1_{[\epsi,\frac{1}{\epsi}]}(t)t^{-1-\alpha}\d t,
 \quad 0 < \epsi < 1.
\end{equation}
Put $M_\epsi \ov{\mathrm{def}}{=} \sigma_\epsi((0,\infty))$. We can use the same free group factor $\cal{A} \ov{\mathrm{def}}{=} \VN(\mathbb{F}_\infty)$ with its canonical tracial state $\varphi$ for all $\epsi$. Indeed, take one free generator for a diffuse abelian algebra $\cal{D}$ and the remaining generators for a free standard semicircular family $(s_i)_{i\geq 1}$ free from $\cal{D}$. Each generator has Haar distribution, so that one can use its argument divided by $2\pi$, with values in $[0,1)$, followed by the quantile function of the desired law. Freeness follows from the reduced word rule, first for Laurent polynomials and then by bounded strong approximation. See \cite[Chapter 6, Propositions 3--5 and Example 7 pp.~169--172]{MiS17}.

Let $\Lambda_\epsi$ in $\cal{D}$ be obtained in this way from the law $M_\epsi^{-1}\sigma_\epsi$. Identify $\cal{D}$ with $\L^\infty(\sigma_\epsi)$ by this variable, since the distribution function is strictly increasing on its support. We put
$$
 \tau_\epsi \ov{\mathrm{def}}{=} M_\epsi\varphi,\quad
 c_k^{(\epsi)} \ov{\mathrm{def}}{=} \Big(\frac{M_\epsi}{2}\Big)^{\frac{1}{2}}(s_{2k-1}+\i s_{2k}),\quad
 h_k^{(\epsi)} \ov{\mathrm{def}}{=} \Lambda_\epsi^{\frac{1}{2}} c_k^{(\epsi)} \Lambda_\epsi^{\frac{1}{2}}.
$$
Write $Z_x^{(\epsi)} \ov{\mathrm{def}}{=} \sum_k x_k \ot h_k^{(\epsi)}$. Its $\L^p$-norm is computed with the trace $\Tr \ot \tau_\epsi$. The joint law of the weights and circular variables is invariant under permutations of the indices $k$ and under simultaneous replacement of the circular variables by their adjoints. Indeed, the latter operation changes the signs of the even semicircular variables, preserving freeness and their individual distributions.

Until the end of this section we omit the superscript and subscript $\epsi$ on the variables and the trace. Write $E$ for the trace preserving conditional expectation onto $\cal{D}$, see \cite[Section 7 p.~1490]{PiX03}. By \cite[Chapter 6, Definition 9 and the computation pp.~173--174]{MiS17} and \cite[Theorem 3.6, (3.18) p.~1519]{NSS02}, the only nonzero $\cal{D}$-valued cumulants of the circular variables and their adjoints are the second cumulants
\begin{equation}
\label{covariance-ck}
 E(c_k^* d c_l) = E(c_k d c_l^*) = \delta_{kl}\tau(d)1,\quad d \in \cal{D}.
\end{equation}
Indeed, in the latter reference take the intermediate algebra to be $\cal{D}$ and the smaller algebra to be the scalars. The restriction of $\varphi$ to $\cal{D}$ is faithful. Each scalar cumulant is multiplied by the product of the $\varphi$-means of the intervening coefficients. For the second cumulant the rescaling gives $M_\epsi\varphi(d) = \tau(d)$.

For $s > 0$ and $U \geq 0$ put
$$
 Y \ov{\mathrm{def}}{=} Z_x^* Z_x,\quad
 f_{\epsi,x}(s) \ov{\mathrm{def}}{=} (\Tr\ot\tau)(Y(s+Y)^{-1}),\quad
 F_\epsi(U) \ov{\mathrm{def}}{=} \int_\epsi^{\frac{1}{\epsi}} t^{-\alpha}(1+tU)^{-1}\d t.
$$
For $x \in \cal{G}_{m,n}$ we need only the following specialization of \cite[Proposition 4.4 (1)--(2) pp.~12--15]{Arh26b}. For each $s > 0$ there is a pair $P_s,Q_s \in \PD_m$ satisfying
\begin{align}
\label{system-s}
 P_s &= s^{-1}\Phi_x(F_\epsi(Q_s)),\quad Q_s = s^{-1}\Phi_x^*(F_\epsi(P_s)),\\
\label{f-sigma}
 f_{\epsi,x}(s) &= \Tr\big(Q_s F_\epsi(Q_s)\big).
\end{align}
To specify the normalization, we derive these identities directly from the operator-valued Cauchy transform formula. Put $H \ov{\mathrm{def}}{=} \left[\begin{smallmatrix}0&Z_x\\Z_x^*&0\end{smallmatrix}\right]$ and amplify $E$ entrywise. By \eqref{covariance-ck}, $H$ is semicircular over $\M_{2m}(\cal{D})$ with covariance
$$
 \eta(b)(t) =
 t\diag\bigg(\Phi_x\Big(\int u b_{22}(u)\d\sigma_\epsi(u)\Big),
 \Phi_x^*\Big(\int u b_{11}(u)\d\sigma_\epsi(u)\Big)\bigg).
$$
All evaluations in $\cal{D}$ are understood $\sigma_\epsi$-almost everywhere. Here $b_{ij}$ are the four $m \times m$ blocks. Indeed, in each entry of a matrix moment, expand along matrix indices and sum the nested pairings of \cite[Chapter 9, Definition 7 and Remark 9 pp.~240--241]{MiS17}. Removing an innermost pair contracts its intermediate indices by matrix multiplication. Opposite stars give the displayed covariance, with the two inside weights contributing $u$ and the outside weights contributing $t$. Equal stars give zero. Iteration leaves precisely the nested pairings for $\eta$.

For $G(z) \ov{\mathrm{def}}{=} E((z-H)^{-1})$, \cite[Chapter 9, Definition 10 and Theorem 11 (1), (4) p.~242]{MiS17} gives $(z-\eta(G(z)))G(z) = 1$, first for large $|z|$ by the convergent expansion at infinity and then for $\Im z > 0$ by analyticity. At $z = \i\sqrt{s}$ the diagonal blocks of $G$ are $-\i\sqrt{s}R_1$ and $-\i\sqrt{s}R_2$, where $R_1 \ov{\mathrm{def}}{=} E((s+Z_xZ_x^*)^{-1})$ and $R_2 \ov{\mathrm{def}}{=} E((s+Y)^{-1})$. Thus $sR_1(t) = (1+tP_s)^{-1}$ and $sR_2(t) = (1+tQ_s)^{-1}$ with
$$
 P_s \ov{\mathrm{def}}{=} \Phi_x\Big(\int u R_2(u)\d\sigma_\epsi(u)\Big),\quad
 Q_s \ov{\mathrm{def}}{=} \Phi_x^*\Big(\int u R_1(u)\d\sigma_\epsi(u)\Big).
$$
The lower bound $(s+\norm{Z_x}^2)^{-1}1$ on the resolvents gives $P_s,Q_s > 0$ by regularity. Substitution gives \eqref{system-s}, and integrating $1-sR_2$ gives \eqref{f-sigma}.

We now use $r = \tfrac{p}{2}$ in place of the exponent $\tfrac{1}{2}$ of \cite[Proposition 4.4 (3)]{Arh26b}. Put
\begin{equation}
\label{def-beta-r}
\beta_r
\ov{\mathrm{def}}{=} \bigg(\int_0^\infty \frac{u^{r-1}}{1+u} \d u\bigg)^{-1}
= \frac{\sin(\pi r)}{\pi}.
\end{equation}
For any $y > 0$, substitution of $s = yu$ gives $y^r = \beta_r\int_0^\infty s^{r-1}y(s+y)^{-1}\d s$. The identity also holds for $y = 0$. The integrand is nonnegative, so spectral calculus and Tonelli's theorem give
\begin{equation}
\label{Lp-norm-integral}
 \bnorm{Z_x^{(\epsi)}}_p^p = \beta_r\int_0^\infty s^{r-1} f_{\epsi,x}(s)\d s.
\end{equation}
This holds for all tuples. We shall use \eqref{system-s} only for $x \in \cal{G}_{m,n}$.

\section{Truncated power laws}
\label{sec:asymptotics}
In the rest of the paper, norms involving $Z_x^{(\epsi)}$ are computed with the unnormalized matrix trace and $\tau_\epsi$.

We let
\begin{equation}
\label{def-kappa}
\kappa
\ov{\mathrm{def}}{=} \int_0^\infty \frac{u^{-\alpha}}{1+u} \d u = \frac{\pi}{\sin(\pi\alpha)}
\quad \text{and} \quad
C_p
\ov{\mathrm{def}}{=} 2\theta\beta_r\kappa^{1+r}.
\end{equation}
The endpoint constant in \cite[Theorem 5.4 p.~18]{Arh26b} is recovered by substituting $p = 1$ in this expression. The cutoff estimates and the decomposition into three integrals follow the approach of \cite[Lemma 5.1, Proposition 5.2 and Theorem 5.4 pp.~16--19]{Arh26b}. We keep track of the two powers for $1 < p < 2$. For the central estimate we locate the resolvent pair by cutting a geodesic at distance one. This avoids a second fixed point argument for the truncated system. For any $q > 0$ put
\begin{equation}
\label{def-omega}
\omega_\epsi(q)
\ov{\mathrm{def}}{=} \frac{1}{\kappa\delta}\epsi^{\delta}q^{\delta}+\frac{1}{\kappa\alpha}\epsi^{\alpha}q^{-\alpha}.
\end{equation}

\begin{lemma}
\label{lemma-F-eps}
Let $0 < \epsi < 1$.
\begin{enumerate}
\item For any $q > 0$, we have $\big(1-\omega_\epsi(q)\big)\kappa q^{-\delta} \leq F_\epsi(q) \leq \kappa q^{-\delta}$.

\item Let $0 < q_- \leq q_+$ and let $X \in \PD_m$ whose spectrum is contained in $[q_-,q_+]$. Put $\omega \ov{\mathrm{def}}{=}\frac{1}{\kappa\delta}\epsi^{\delta}q_+^{\delta}+\frac{1}{\kappa\alpha}\epsi^{\alpha}q_-^{-\alpha}$. Then $(1-\omega)\kappa X^{-\delta} \leq F_\epsi(X) \leq \kappa X^{-\delta}$ and $(1-\omega)\kappa X^{\alpha} \leq XF_\epsi(X) \leq \kappa X^{\alpha}$.

\item We have $M_\epsi \leq \frac{1}{\alpha}\epsi^{-\alpha}$ and $\int_0^\infty t \d\sigma_\epsi(t) \leq \frac{1}{\delta}\epsi^{-\delta}$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. With the change of variables $u = tq$, we have $\int_0^\infty t^{-\alpha}(1+tq)^{-1} \d t \ov{\eqref{def-kappa}}{=} \kappa q^{\alpha-1} = \kappa q^{-\delta}$. Hence $F_\epsi(q) = \int_\epsi^{\frac{1}{\epsi}} t^{-\alpha}(1+tq)^{-1} \d t \leq \kappa q^{-\delta}$ and
$$
\kappa q^{-\delta}-F_\epsi(q)
=\int_0^\epsi \frac{t^{-\alpha}}{1+tq} \d t+\int_{\frac{1}{\epsi}}^\infty \frac{t^{-\alpha}}{1+tq} \d t
\leq \int_0^\epsi t^{-\alpha} \d t+\frac{1}{q}\int_{\frac{1}{\epsi}}^\infty t^{-1-\alpha} \d t
=\frac{\epsi^{\delta}}{\delta}+\frac{\epsi^{\alpha}}{\alpha q}.
$$
Dividing by $\kappa q^{-\delta}$, and using $q^{\delta-1} = q^{-\alpha}$, we obtain the first point.

2. The matrices $F_\epsi(X)$, $X^{-\delta}$ and $X^\alpha = X \cdot X^{-\delta}$ are functions of $X$. Hence the second point follows from the first one by considering an orthonormal basis of eigenvectors of $X$, since $\omega_\epsi(q) \leq \omega$ for any $q \in [q_-,q_+]$.

3. We have $\int_\epsi^{\frac{1}{\epsi}} t^{-1-\alpha} \d t \leq \frac{1}{\alpha}\epsi^{-\alpha}$ and $\int_\epsi^{\frac{1}{\epsi}} t^{-\alpha} \d t \leq \frac{1}{\delta}\epsi^{-\delta}$.
\end{proof}

Let $m,n \geq 1$ be integers and let $x \in \cal{G}_{m,n}$. We denote by $(P_*,Q_*)$ the solution of the system \eqref{pure-system} with $\gamma = \kappa$, see Proposition \ref{prop-pure-system}. So, we have
\begin{equation}
\label{sol-bis}
P_*
=\kappa\Phi_x\big(Q_*^{-\delta}\big)
\quad \text{and} \quad
Q_*
=\kappa\Phi_x^*\big(P_*^{-\delta}\big),
\end{equation}
and $\kappa\Tr(Q_*^\alpha) = \kappa^{1+r}\mathrm{N}_p(x)^p$ by \eqref{N-via-Q}. We fix $0 < a \leq b$ such that the spectra of $P_*$ and $Q_*$ are contained in $[a,b]$. For any $0 < \epsi < 1$ and any $s > 0$, we let
\begin{equation}
\label{def-omega-s}
\omega_x(\epsi,s) \ov{\mathrm{def}}{=} \frac{(\e b)^{\delta}}{\kappa\delta}\epsi^{\delta}s^{-\frac{\delta}{\theta}}+\frac{1}{\kappa\alpha}\Big(\frac{\e}{a}\Big)^{\alpha}\epsi^{\alpha}s^{\frac{\alpha}{\theta}}.
\end{equation}

\begin{prop}
\label{prop-bulk}
Let $m,n \geq 1$ be integers and let $x \in \cal{G}_{m,n}$. Put $K_x \ov{\mathrm{def}}{=} \kappa^{1+r}\mathrm{N}_p(x)^p$. For any $0 < \epsi < 1$ and any $s > 0$ such that $\omega \ov{\mathrm{def}}{=} \omega_x(\epsi,s) \leq \frac{1-\delta}{2}$, we have
\begin{equation}
\label{bulk-estimate}
(1-\omega)^2K_xs^{-r}
\leq f_{\epsi,x}(s)
\leq (1-\omega)^{-1}K_xs^{-r}.
\end{equation}
\end{prop}

\begin{proof}
Put $U \ov{\mathrm{def}}{=} s^{-\frac{1}{\theta}}P_*$ and $V \ov{\mathrm{def}}{=} s^{-\frac{1}{\theta}}Q_*$. This pair is fixed by the map $T_0$ obtained by replacing $F_\epsi(W)$ on the right hand side of \eqref{system-s} by $\kappa W^{-\delta}$, since $\theta = 1+\delta$. Denote the actual right hand side by $T_\epsi$. Write $d$ for the distance $\dist_2$ of the proof of Proposition \ref{prop-pure-system}, and $u \ov{\mathrm{def}}{=} (U,V)$. Then $T_0$ has Lipschitz constant $\delta$ and $T_\epsi$ is nonexpansive. Indeed, $F_\epsi$ reverses order and $F_\epsi(\lambda W) \geq \lambda^{-1}F_\epsi(W)$ for $\lambda \geq 1$ by the spectral calculus.

If $d(w,u) \leq 1$, the spectra of both components of $w$ belong to $[\e^{-1}as^{-\frac{1}{\theta}},\e bs^{-\frac{1}{\theta}}]$. By Lemma \ref{lemma-F-eps} and \eqref{def-omega-s},
$$
 (1-\omega)T_0(w) \leq T_\epsi(w) \leq T_0(w)
 \quad\text{componentwise}.
$$
Hence, with $b_0 \ov{\mathrm{def}}{=} -\log(1-\omega)$, we have
\begin{equation}
\label{stability}
 d(T_\epsi(w),u) \leq b_0+\delta d(w,u).
\end{equation}
Here $b_0 < 1-\delta$, since $\omega \leq \tfrac{1-\delta}{2}$ and $-\log(1-t) < 2t$ for $0 < t \leq \tfrac{1}{2}$.

We claim that $w_s \ov{\mathrm{def}}{=} (P_s,Q_s)$ belongs to this ball. Otherwise put $D \ov{\mathrm{def}}{=} d(w_s,u) > 1$. For each component $A$ of $u$ and the corresponding component $B$ of $w_s$, form
$$
 A^{\frac{1}{2}}\big(A^{-\frac{1}{2}}BA^{-\frac{1}{2}}\big)^{\frac{1}{D}}A^{\frac{1}{2}}.
$$
The resulting pair $w$ satisfies $d(w,u) = 1$ and $d(w,w_s) = D-1$. Indeed, congruence by an invertible matrix preserves the order comparisons, and after congruence the two distances are obtained from the logarithms of eigenvalues of the same matrix. Consequently
$$
 D \leq d(T_\epsi(w_s),T_\epsi(w))+d(T_\epsi(w),u)
 \ov{\eqref{stability}}{\leq} D-1+b_0+\delta < D,
$$
a contradiction. Applying \eqref{stability} to the fixed point gives $d(w_s,u) \leq \tfrac{b_0}{1-\delta} = \tfrac{b_0}{\alpha}$. By the min--max principle the eigenvalues of $Q_s$ in increasing order are between those of $\e^{-\frac{b_0}{\alpha}}V$ and $\e^{\frac{b_0}{\alpha}}V$. Hence
$$
 (1-\omega)^2\kappa\Tr(V^\alpha)
 \leq \Tr\big(Q_s F_\epsi(Q_s)\big)
 \leq (1-\omega)^{-1}\kappa\Tr(V^\alpha)
$$
by Lemma \ref{lemma-F-eps}. Since $\kappa\Tr(V^\alpha) \ov{\eqref{N-via-Q}}{=} K_xs^{-r}$, this proves \eqref{bulk-estimate}.
\end{proof}

\begin{thm}
\label{th-asymptotic}
Let $m,n \geq 1$ be integers and let $x \in \cal{G}_{m,n}$. As $\epsi \to 0$, we have
\begin{equation}
\label{bounded-remainder}
\bnorm{Z_x^{(\epsi)}}_{\L^p(\M_m \otvn \cal{A})}^p
= C_p\mathrm{N}_p(x)^p\log\frac{1}{\epsi}+O_x(1).
\end{equation}
\end{thm}

\begin{proof}
Write
$$
\omega_x(\epsi,s)
= A_x\epsi^{\delta}s^{-\frac{\delta}{\theta}}
+B_x\epsi^{\alpha}s^{\frac{\alpha}{\theta}},
$$
where $A_x,B_x > 0$ are the constants of \eqref{def-omega-s}. Choose $a_x > 0$ sufficiently large and $b_x > 0$ sufficiently small that
$$
A_xa_x^{-\frac{\delta}{\theta}}+B_xb_x^{\frac{\alpha}{\theta}}
\leq \frac{1-\delta}{2}.
$$
For $0 < \epsi < (\frac{b_x}{a_x})^{\frac{1}{2\theta}}$, the interval $I_\epsi \ov{\mathrm{def}}{=} [a_x\epsi^{\theta},b_x\epsi^{-\theta}]$ is nonempty. For $s \in I_\epsi$, we have $\epsi^{\delta}s^{-\frac{\delta}{\theta}} \leq \epsi^{\delta}(a_x\epsi^{\theta})^{-\frac{\delta}{\theta}} = a_x^{-\frac{\delta}{\theta}}$ and $\epsi^{\alpha}s^{\frac{\alpha}{\theta}} \leq \epsi^{\alpha}(b_x\epsi^{-\theta})^{\frac{\alpha}{\theta}} = b_x^{\frac{\alpha}{\theta}}$, hence $\omega_x(\epsi,s) \leq \frac{1-\delta}{2} < \frac{1}{2}$. Since $(1-\omega)^{-1}-1 = \frac{\omega}{1-\omega} \leq 2\omega$ and $1-(1-\omega)^2 \leq 2\omega$ for $0 \leq \omega \leq \frac{1}{2}$, Proposition \ref{prop-bulk} gives
\begin{equation}
\label{bulk-difference}
\big|f_{\epsi,x}(s)-K_xs^{-r}\big|
\leq 2K_x\omega_x(\epsi,s)s^{-r},
\quad s \in I_\epsi.
\end{equation}
Moreover, we have
$$
\int_{I_\epsi}\omega_x(\epsi,s)\frac{\d s}{s}
\leq A_x\epsi^{\delta}\int_{a_x\epsi^{\theta}}^\infty s^{-\frac{\delta}{\theta}}\frac{\d s}{s}+B_x\epsi^{\alpha}\int_0^{b_x\epsi^{-\theta}} s^{\frac{\alpha}{\theta}}\frac{\d s}{s}
=\frac{\theta A_x}{\delta}a_x^{-\frac{\delta}{\theta}}+\frac{\theta B_x}{\alpha}b_x^{\frac{\alpha}{\theta}}.
$$
Consequently, since $\int_{I_\epsi}\frac{\d s}{s} = \log\frac{b_x\epsi^{-\theta}}{a_x\epsi^{\theta}} = 2\theta\log\frac{1}{\epsi}+\log\frac{b_x}{a_x}$, we obtain
$$
\beta_r\int_{I_\epsi}s^{r-1}f_{\epsi,x}(s) \d s
\ov{\eqref{bulk-difference}}{=} \beta_rK_x\int_{I_\epsi}\frac{\d s}{s}+O_x(1)
\ov{\eqref{def-kappa}}{=} C_p\mathrm{N}_p(x)^p\log\frac{1}{\epsi}+O_x(1).
$$
It remains to bound the two tails. As in Section \ref{sec:models}, $E$ denotes the conditional expectation onto $\cal{D}$. Put $Y \ov{\mathrm{def}}{=} (Z_x^{(\epsi)})^*Z_x^{(\epsi)}$. On the one hand, since $Y(s+Y)^{-1} \leq 1$, we have by the definition of $f_{\epsi,x}$ and the third point of Lemma \ref{lemma-F-eps}
\begin{equation}
\label{lower-tail-bound}
f_{\epsi,x}(s) \leq (\Tr \ot \tau_\epsi)(1)
= m M_\epsi
\leq \frac{m}{\alpha}\epsi^{-\alpha}.
\end{equation}
Hence, since $\theta r = \alpha$ by \eqref{relations-parameters},
$$
\beta_r\int_0^{a_x\epsi^{\theta}}s^{r-1} f_{\epsi,x}(s) \d s
\ov{\eqref{lower-tail-bound}}{\leq} \frac{m\beta_r}{\alpha}\epsi^{-\alpha}\int_0^{a_x\epsi^{\theta}} s^{r-1} \d s
= \frac{m\beta_ra_x^r}{\alpha r}\epsi^{\theta r-\alpha}
= \frac{m\beta_ra_x^r}{\alpha r}.
$$
On the other hand, for the upper tail, \eqref{covariance-ck} gives $E((c_k^{(\epsi)})^*\Lambda_\epsi c_l^{(\epsi)}) = \delta_{kl}\tau_\epsi(\Lambda_\epsi)1$. Since $\tau_\epsi \circ E = \tau_\epsi$, it follows that
$$
\tau_\epsi\big((h_k^{(\epsi)})^*h_l^{(\epsi)}\big)
=\tau_\epsi\big(\Lambda_\epsi^{\frac{1}{2}}(c_k^{(\epsi)})^*\Lambda_\epsi c_l^{(\epsi)}\Lambda_\epsi^{\frac{1}{2}}\big)
=\tau_\epsi\big(\Lambda_\epsi E((c_k^{(\epsi)})^*\Lambda_\epsi c_l^{(\epsi)})\big)
=\delta_{kl}\tau_\epsi(\Lambda_\epsi)^2,
$$
where $\tau_\epsi(\Lambda_\epsi) = \int_0^\infty t \d\sigma_\epsi(t)$. Therefore, by the third point of Lemma \ref{lemma-F-eps},
$$
(\Tr \ot \tau_\epsi)(Y)
=\sum_{k,l = 1}^n \Tr(x_k^*x_l)\tau_\epsi\big((h_k^{(\epsi)})^*h_l^{(\epsi)}\big)
= \left(\int_0^\infty t \d\sigma_\epsi(t)\right)^2
   \sum_{k = 1}^n\norm{x_k}_{\S^2_m}^2
	\leq \frac{\epsi^{-2\delta}}{\delta^2}\sum_{k = 1}^n\norm{x_k}_{\S^2_m}^2.
$$
Since $Y(s+Y)^{-1} \leq s^{-1}Y$, we have $f_{\epsi,x}(s) \leq s^{-1}(\Tr \ot \tau_\epsi)(Y)$ by the definition of $f_{\epsi,x}$. Using $\theta(1-r) = 2\delta$, we obtain
$$
\beta_r\int_{b_x\epsi^{-\theta}}^\infty s^{r-1}f_{\epsi,x}(s) \d s
\leq \frac{\beta_r\epsi^{-2\delta}}{\delta^2}\sum_{k = 1}^n\norm{x_k}_{\S^2_m}^2\int_{b_x\epsi^{-\theta}}^\infty s^{r-2} \d s
=\frac{\beta_rb_x^{r-1}}{(1-r)\delta^2}\sum_{k = 1}^n\norm{x_k}_{\S^2_m}^2.
$$
Both tails are nonnegative and bounded independently of $\epsi$. Combining the three intervals in \eqref{Lp-norm-integral} proves \eqref{bounded-remainder}.
\end{proof}

\begin{cor}
\label{cor-asymptotic-all}
Let $m,n \geq 1$ be integers. For any $x \in (\M_m)^n$, we have
\begin{equation}
\label{asymptotic-all}
\lim_{\epsi \to 0} \Big(C_p\log\frac{1}{\epsi}\Big)^{-\frac{1}{p}}\bnorm{Z_x^{(\epsi)}}_{\L^p(\M_m \otvn \cal{A})}
= \mathrm{N}_p(x).
\end{equation}
\end{cor}

\begin{proof}
Put $\nu_\epsi(x) \ov{\mathrm{def}}{=} (C_p\log\frac{1}{\epsi})^{-\frac{1}{p}}\norm{Z_x^{(\epsi)}}_{\L^p(\M_m \otvn \cal{A})}$ for $0 < \epsi < 1$. By Theorem \ref{th-asymptotic}, we have $\lim_{\epsi \to 0} \nu_\epsi(x) = \mathrm{N}_p(x)$ for any $x \in \cal{G}_{m,n}$. Applying this with $m = n = 1$ and $x = (1)$, for which $\mathrm{N}_p(x) = \norm{e_1}_{\OH_1}=1$, we obtain $\lim_{\epsi \to 0}(C_p\log\frac{1}{\epsi})^{-\frac{1}{p}}\norm{h_1^{(\epsi)}}_{\L^p(\cal{A})} = 1$. Since $\norm{h_k^{(\epsi)}}_{\L^p(\cal{A})}$ does not depend on $k$, see Section \ref{sec:models}, there exists $0 < \epsi_0 < 1$ such that $(C_p\log\frac{1}{\epsi})^{-\frac{1}{p}}\norm{h_k^{(\epsi)}}_{\L^p(\cal{A})} \leq 2$ for any $k \geq 1$ and any $0 < \epsi \leq \epsi_0$. For any $a \in \M_m$ and any $h \in \cal{A}$, we have $|a \ot h|^p = |a|^p \ot |h|^p$, hence $\norm{a \ot h}_{\L^p(\M_m \otvn \cal{A})} = \norm{a}_{\S^p_m}\norm{h}_{\L^p(\cal{A})}$. By the triangle inequality, we deduce that for any $x,y \in (\M_m)^n$ and any $0 < \epsi \leq \epsi_0$
$$
|\nu_\epsi(x)-\nu_\epsi(y)|
\leq \nu_\epsi(x-y)
\leq 2\sum_{k = 1}^n\norm{x_k-y_k}_{\S^p_m}.
$$
Let $x \in (\M_m)^n$ and $\mu > 0$. Since $\cal{G}_{m,n}$ is dense in $(\M_m)^n$ and since $\mathrm{N}_p$ is continuous on the finite-dimensional space $(\M_m)^n$, there exists $y \in \cal{G}_{m,n}$ such that $2\sum_k\norm{x_k-y_k}_{\S^p_m} \leq \mu$ and $|\mathrm{N}_p(x)-\mathrm{N}_p(y)| \leq \mu$. Then
\begin{align*}
\limsup_{\epsi \to 0} |\nu_\epsi(x)-\mathrm{N}_p(x)|
&\leq \limsup_{\epsi \to 0} \big(|\nu_\epsi(x)-\nu_\epsi(y)|+|\nu_\epsi(y)-\mathrm{N}_p(y)|\big)+|\mathrm{N}_p(y)-\mathrm{N}_p(x)| \\
&\leq 2\mu.
\end{align*}
This proves \eqref{asymptotic-all}.
\end{proof}

The approximation argument gives no bound on the remainder near a singular tuple. We can nevertheless obtain a bounded remainder for each such tuple by a compression before applying Theorem \ref{th-asymptotic}.

\begin{cor}
\label{cor-singular}
Let $m,n \geq 1$ be integers. For any $x \in (\M_m)^n$, we have
$$
 \bnorm{Z_x^{(\epsi)}}_p^p = C_p\mathrm{N}_p(x)^p\log\frac{1}{\epsi}+O_{p,x}(1)
 \quad\text{as }\epsi \to 0.
$$
\end{cor}

\begin{proof}
Suppose $x \neq 0$. Put $a_k \ov{\mathrm{def}}{=} \left[\begin{smallmatrix}0&x_k\\ x_k^*&0\end{smallmatrix}\right]$ and let $q$ be the support of $\sum_k a_k^2$. The kernel of this sum is the intersection of the kernels of the $a_k$'s, so $a_k = qa_kq$ by selfadjointness. Let $b_k$ be the restriction of $a_k$ to the range of $q$ in a fixed orthonormal basis. For $d \ov{\mathrm{def}}{=} \Tr(q)$, we have $b \in \cal{G}_{d,n}$ since $\sum_k b_k^2$ is invertible. Extension by zero preserves the unnormalized trace of the $p$th power of the absolute value. Thus, writing $x^* \ov{\mathrm{def}}{=} (x_k^*)_k$, we have
$$
 \bnorm{Z_b^{(\epsi)}}_p^p
 = \bnorm{Z_a^{(\epsi)}}_p^p
 = \bnorm{Z_x^{(\epsi)}}_p^p + \bnorm{Z_{x^*}^{(\epsi)}}_p^p
 = 2\bnorm{Z_x^{(\epsi)}}_p^p.
$$
The middle equality follows by multiplying the off-diagonal block matrix by its adjoint. For the last equality we use traciality and the invariance of the joint distribution under $h_k^{(\epsi)} \mapsto (h_k^{(\epsi)})^*$ recalled in Section \ref{sec:models}. Equality of moments gives equality of the norms by polynomial approximation on a compact spectral interval at each fixed $\epsi$. Dividing by $C_p\log\tfrac{1}{\epsi}$ and applying Corollary \ref{cor-asymptotic-all} gives $\mathrm{N}_p(b)^p = 2\mathrm{N}_p(x)^p$. Theorem \ref{th-asymptotic} applied to the fixed tuple $b$ proves the assertion. For $x = 0$ both sides vanish with zero remainder.
\end{proof}

\section{Proof of the main theorem}
\label{sec:main}

\paragraph{Ultrapowers of noncommutative \texorpdfstring{$\L^p$}{Lp}-spaces}
Let $\cal{N}$ be a von Neumann algebra and let $\cal{U}$ be a free ultrafilter on $\N$. We denote by $\L^p(\cal{N})_{\cal{U}}$ the Banach space ultrapower of $\L^p(\cal{N})$, that is the quotient of the space of bounded sequences of $\L^p(\cal{N})$ by the subspace of sequences $(h_j)$ with $\lim_{\cal{U}}\norm{h_j}_p = 0$, equipped with the norm $\norm{(h_j)^\bullet} = \lim_{\cal{U}}\norm{h_j}_p$. We denote by $\tilde{\cal{N}}$ the C*-algebraic ultrapower of $\cal{N}$, that is the quotient of $\ell^\infty(\N,\cal{N})$ by the ideal of sequences $(y_j)$ with $\lim_{\cal{U}}\norm{y_j} = 0$. The space $\L^p(\cal{N})_{\cal{U}}$ is a $\tilde{\cal{N}}$-bimodule for the actions $(y_j)^\bullet \cdot (h_j)^\bullet \cdot (z_j)^\bullet \ov{\mathrm{def}}{=} (y_jh_jz_j)^\bullet$, which are well defined by \eqref{Holder}. We use the following results of Raynaud. Realize $\cal{N}$ on a Hilbert space $H$ such that any normal positive functional on $\cal{N}$ is a vector functional, which is possible by \cite[p.~44]{Ray02} after an amplification. Then there exist a von Neumann algebra $\cal{M}$, namely the weak operator closure of $\tilde{\cal{N}}$ acting on the Hilbert space ultrapower of $H$, and a unital injective *-homomorphism $\tilde{\cal{N}} \to \cal{M}$, see \cite[p.~44]{Ray02}, such that the ultrapower $(\cal{N}_*)_{\cal{U}}$ identifies with the predual $\cal{M}_*$ \cite[Theorem 1.1 p.~44]{Ray02}. By \cite[Theorem 3.6 p.~59]{Ray02}, there exists a linear bijective isometry
\begin{equation}
\label{Raynaud-isometry}
\Theta_p \co \L^p(\cal{N})_{\cal{U}} \to \L^p(\cal{M})
\end{equation}
which preserves the adjoint operations, the positivity and the $\tilde{\cal{N}}$-bimodule structures, where $\tilde{\cal{N}}$ acts on $\L^p(\cal{M})$ through the inclusion $\tilde{\cal{N}} \subset \cal{M}$.

\paragraph{A common semifinite algebra}
Since the model in Section \ref{sec:models} uses one algebra $\cal{A}$, we may take
\begin{equation}
\label{def-algebra-N}
 \cal{N} \ov{\mathrm{def}}{=} \B(\ell^2)\otvn \cal{A}.
\end{equation}
This algebra is semifinite with trace $\Tr\ot\varphi$. For any $a,b \geq 1$, put $u_{ab} \ov{\mathrm{def}}{=} e_{ab}\ot 1$. For any integer $j \geq 1$, let $\epsi_j \ov{\mathrm{def}}{=} \e^{-j}$ and $q_j \ov{\mathrm{def}}{=} \sum_{a = 1}^j u_{aa}$. Let $D_j$ be the Haagerup density in $\L^1(\cal{N})$ of the normal positive functional $\psi_j$ given by
$$
 \psi_j(z) \ov{\mathrm{def}}{=} (\Tr_j\ot\tau_{\epsi_j})(q_j z q_j),\quad z \in \cal{N},
$$
where $\Tr_j$ is unnormalized. We regard $\M_j\otvn\cal{A}$ as the corner $q_j\cal{N}q_j$. Put
\begin{equation}
\label{def-yjk}
 y_{j,k} \ov{\mathrm{def}}{=} (C_pj)^{-\frac{1}{p}}
 (e_{11}\ot h_k^{(\epsi_j)})D_j^{\frac{1}{p}} \in \L^p(\cal{N}).
\end{equation}

\begin{lemma}
\label{lemma-yjk}
Let $m,n \geq 1$ be integers and let $x \in (\M_m)^n$. For any $j \geq m$, we have
\begin{equation}
\label{finite-level}
 \Bgnorm{\sum_{k = 1}^n\sum_{a,b = 1}^m (x_k)_{ab}u_{a1}y_{j,k}u_{1b}}_{\L^p(\cal{N})}
 = (C_pj)^{-\frac{1}{p}}\bnorm{Z_x^{(\epsi_j)}}_{\L^p(\M_m \otvn \cal{A},\Tr\ot\tau_{\epsi_j})}.
\end{equation}
The left hand side tends to $\mathrm{N}_p(x)$ as $j \to \infty$. In particular, $(y_{j,k})_j$ is bounded in $\L^p(\cal{N})$ for each $k$.
\end{lemma}

\begin{proof}
By the bimodule identification in \cite[p.~153]{RaX03}, $q_j D_j q_j = D_j$. For $z \in q_j\cal{N}q_j$ and $a \in \cal{N}$ we have $\psi_j(za) = \psi_j(az)$ by compression and traciality in the corner. Hence $zD_j = D_jz$. In particular each unitary in the corner, extended by the identity on the complement, fixes $D_j$ under conjugation. It therefore commutes with the spectral projections of $D_j$, and so does every element of the corner. Indeed, subtracting the extensions of $u$ and $-u$ gives $2u$, and the unitaries span the corner since any selfadjoint contraction is the real part of a unitary by functional calculus. Thus $z \mapsto zD_j^{\frac{1}{p}}$ is a bimodule map over this corner. Since $|zD_j^{\frac{1}{p}}|^p = |z|^pD_j$, we have
$$
 \bnorm{zD_j^{\frac{1}{p}}}_p^p = \psi_j(|z|^p) = (\Tr_j\ot\tau_{\epsi_j})(|z|^p).
$$
For $j \geq m$, the element in \eqref{finite-level} is the image under this map of $(C_pj)^{-\frac{1}{p}} Z_x^{(\epsi_j)}$ extended by zero to size $j$. This extension preserves the trace of the $p$th power of the absolute value. The convergence follows from \eqref{asymptotic-all}, and the last assertion follows by taking $m = n = 1$ and using permutation invariance.
\end{proof}

\paragraph{Proof of Theorem \ref{th-main-intro}}
We now state and prove a precise version of Theorem \ref{th-main-intro}.

\begin{thm}
\label{th-main}
Let $1 < p < 2$ and let $\cal{U}$ be a free ultrafilter on $\N$. Consider the von Neumann algebra $\cal{N}$ of \eqref{def-algebra-N}, the von Neumann algebra $\cal{M}$ and the isometry $\Theta_p$ of \eqref{Raynaud-isometry}. Put $y_k \ov{\mathrm{def}}{=} \Theta_p((y_{j,k})_j^\bullet) \in \L^p(\cal{M})$ for $k \geq 1$. There exists a $\sigma$-finite projection $e$ of $\cal{M}$ such that $y_k \in e\L^p(\cal{M})e$ for any $k \geq 1$, and the linear map $e_k \mapsto \iota_e^{-1}(y_k)$ extends to a complete isometry $J \co \OH \to \L^p(e\cal{M}e)$, where $\iota_e$ is the map of \eqref{corner}. In particular, Theorem \ref{th-main-intro} holds with the $\sigma$-finite von Neumann algebra $\cal{M}_p \ov{\mathrm{def}}{=} e\cal{M}e$.
\end{thm}

\begin{proof}
The elements $y_k$ are well defined by Lemma \ref{lemma-yjk}. We denote by $v_{ab}$ the image in $\cal{M}$ of the element $(u_{ab})^\bullet$ of $\tilde{\cal{N}}$ given by the constant sequence $u_{ab}$. Since $\tilde{\cal{N}} \to \cal{M}$ is a *-homomorphism, the $v_{ab}$'s are matrix units of $\cal{M}$, that is $v_{ab}^* = v_{ba}$ and $v_{ab}v_{cd} = \delta_{bc}v_{ad}$ for any $a,b,c,d \geq 1$.

\textit{Step 1. The $\sigma$-finite corner.} Since $u_{11}y_{j,k}u_{11} = y_{j,k}$ for any $j$, the bimodule property of $\Theta_p$ gives $v_{11}y_kv_{11} = y_k$. Hence the left and right supports of $y_k$ are smaller than $v_{11}$. Let $s$ be the supremum of the projections $l(y_k)$ and $r(y_k)$, $k \geq 1$. By the support facts in Subsection \ref{subsec:Haagerup}, the projection $s$ is $\sigma$-finite, and $s \leq v_{11}$. Moreover $s \neq 0$, since $\norm{y_1}_p = \lim_{\cal{U}}\norm{y_{j,1}}_p = 1$ by Lemma \ref{lemma-yjk}. For any $a \geq 1$, put $s_a \ov{\mathrm{def}}{=} v_{a1}sv_{1a}$. Since $s \leq v_{11}$, we have $s_a^2 = v_{a1}sv_{11}sv_{1a} = s_a$ and $s_as_b = v_{a1}sv_{1a}v_{b1}sv_{1b} = 0$ if $a \neq b$. Hence $(s_a)_{a \geq 1}$ is a sequence of mutually orthogonal projections. Let $\varphi_s$ be a faithful normal state on $s\cal{M}s$. The normal positive functional $y \mapsto \varphi_s(sv_{1a}yv_{a1}s)$ on $\cal{M}$ has support $s_a$. Indeed, $v_{a1}s$ is a partial isometry with initial projection $s$ and final projection $s_a$, so for any projection $f \in \cal{M}$ we have $\varphi_s(sv_{1a}(1-f)v_{a1}s) = 0$ if and only if $(1-f)v_{a1}s = 0$, that is if and only if $s_a \leq f$. Hence each $s_a$ is $\sigma$-finite and, by the support facts in Subsection \ref{subsec:Haagerup}, the projection $e \ov{\mathrm{def}}{=} \sum_{a \geq 1}s_a$ is $\sigma$-finite. For any $a,b \geq 1$, put $w_{ab} \ov{\mathrm{def}}{=} v_{a1}sv_{1b}$. Using again $s \leq v_{11}$, we see that $(w_{ab})$ is a family of matrix units of the von Neumann algebra $e\cal{M}e$, with $w_{aa} = s_a$. Moreover, $y_k = sy_ks = w_{11}y_kw_{11}$ belongs to $e\L^p(\cal{M})e$. We let $\cal{M}_p \ov{\mathrm{def}}{=} e\cal{M}e$ and we identify $e\L^p(\cal{M})e$ with $\L^p(\cal{M}_p)$ by the map $\iota_e$ of \eqref{corner}. With this identification, $\L^p(\cal{M}_p)$ is equipped with the operator space structure of Subsection \ref{subsec:Haagerup}, and the products by elements of $\cal{M}_p$ are those of $\L^p(\cal{M})$.

\textit{Step 2. The norms at a fixed matrix level.} Let $m,n \geq 1$ be integers and let $x \in (\M_m)^n$. Put $Y_{ab} \ov{\mathrm{def}}{=} \sum_{k = 1}^n (x_k)_{ab}y_k \in \L^p(\cal{M}_p)$ for $1 \leq a,b \leq m$. We claim that
\begin{equation}
\label{key-equality}
\Bgnorm{\sum_{k = 1}^n x_k \ot y_k}_{\S^p_m(\L^p(\cal{M}_p))}
=\mathrm{N}_p(x).
\end{equation}
By Proposition \ref{prop-Fubini} applied to the $\sigma$-finite von Neumann algebra $\cal{M}_p$, the left-hand side of \eqref{key-equality} is equal to the norm of $Y \ov{\mathrm{def}}{=} \sum_{a,b = 1}^m e_{ab} \ot Y_{ab}$ in $\L^p(\M_m \otvn \cal{M}_p)$. Consider the element $S \ov{\mathrm{def}}{=} \sum_{a = 1}^m e_{1a} \ot w_{a1}$ of $\M_m \otvn \cal{M}_p$. We have
$$
S^*S
=\sum_{a,b = 1}^m e_{a1}e_{1b} \ot w_{1a}w_{b1}
=\sum_{a = 1}^m e_{aa} \ot w_{11}
\quad \text{and} \quad
SS^*
=\sum_{a,b = 1}^m e_{1a}e_{b1} \ot w_{a1}w_{1b}
=e_{11} \ot \sum_{a = 1}^m w_{aa}.
$$
In particular $\norm{S} \leq 1$. Since $Y_{ab} = w_{11}Y_{ab}w_{11}$, we have $(S^*S)Y(S^*S) = Y$, and a computation gives
$$
SYS^*
=\sum_{a,b,c,d = 1}^m e_{1c}e_{ab}e_{d1} \ot w_{c1}Y_{ab}w_{1d}
=e_{11} \ot \sum_{a,b = 1}^m w_{a1}Y_{ab}w_{1b}.
$$
By the H\"older inequality \eqref{Holder} in $\L^p(\M_m \otvn \cal{M}_p)$, we obtain $\norm{SYS^*}_p \leq \norm{Y}_p$ and $\norm{Y}_p = \norm{S^*(SYS^*)S}_p \leq \norm{SYS^*}_p$. Moreover, by the identification \eqref{corner} applied to the projection $e_{11} \ot 1$ of $\M_m \otvn \cal{M}_p$, whose corner is isomorphic to $\cal{M}_p$, we have $\norm{e_{11} \ot W}_{\L^p(\M_m \otvn \cal{M}_p)} = \norm{W}_{\L^p(\cal{M}_p)}$ for any $W \in \L^p(\cal{M}_p)$. We deduce that
$$
\norm{Y}_{\L^p(\M_m \otvn \cal{M}_p)}
=\Bgnorm{\sum_{a,b = 1}^m w_{a1}Y_{ab}w_{1b}}_{\L^p(\cal{M}_p)}
=\Bgnorm{\sum_{a,b = 1}^m v_{a1}Y_{ab}v_{1b}}_{\L^p(\cal{M})},
$$
where we used $w_{a1}Y_{ab}w_{1b} = v_{a1}sY_{ab}sv_{1b} = v_{a1}Y_{ab}v_{1b}$ and the fact that $\iota_e$ is isometric. Now, by the linearity and the bimodule property of $\Theta_p$, we have
$$
\sum_{a,b = 1}^m v_{a1}Y_{ab}v_{1b}
=\Theta_p\bigg(\Big(\sum_{k = 1}^n\sum_{a,b = 1}^m (x_k)_{ab}u_{a1}y_{j,k}u_{1b}\Big)_j^\bullet\bigg).
$$
Since $\Theta_p$ is isometric, the definition of the norm of the ultrapower and Lemma \ref{lemma-yjk} give
\begin{align*}
\Bgnorm{\sum_{a,b = 1}^m v_{a1}Y_{ab}v_{1b}}_{\L^p(\cal{M})}
&=\lim_{\cal{U}}\Bgnorm{\sum_{k = 1}^n\sum_{a,b = 1}^m (x_k)_{ab}u_{a1}y_{j,k}u_{1b}}_{\L^p(\cal{N})} \\
&\ov{\eqref{finite-level}}{=}\lim_{j \to \infty}(C_pj)^{-\frac{1}{p}}\bnorm{Z_x^{(\epsi_j)}}_{\L^p(\M_m \otvn \cal{A},\Tr\ot\tau_{\epsi_j})}
\ov{\eqref{asymptotic-all}}{=}\mathrm{N}_p(x),
\end{align*}
since a free ultrafilter contains the cofinite set of indices $j \geq m$ and the ordinary limit exists. This proves \eqref{key-equality}.

\textit{Step 3. The complete isometry.} Let $V \ov{\mathrm{def}}{=} \bigcup_{n \geq 1} \OH_n$ be the dense subspace of finitely supported vectors of $\OH$, and let $J_0 \co V \to \L^p(\cal{M}_p)$ be the linear map defined by $J_0(e_k) \ov{\mathrm{def}}{=} y_k$, where we use the identification of Step 1. Let $n \geq 1$. By \eqref{key-equality} and the definition \eqref{def-N} of $\mathrm{N}_p$, the map $\Id_{\S^p_m} \ot J_0|_{\OH_n} \co \S^p_m(\OH_n) \to \S^p_m(\L^p(\cal{M}_p))$ is an isometry for any integer $m \geq 1$. By the second point of Subsection \ref{subsec:Schatten}, the restriction of $J_0$ to $\OH_n$ is a complete isometry. Since any element of $\M_m(V)$ belongs to $\M_m(\OH_n)$ for some $n$, and since the inclusions $\OH_n \subset \OH_{n'}$ for $n \leq n'$ are complete isometries, the map $J_0 \co V \to \L^p(\cal{M}_p)$ is a complete isometry. Since $V$ is dense in $\OH$ and $\L^p(\cal{M}_p)$ is complete, the map $J_0$ extends to a complete isometry $J \co \OH \to \L^p(\cal{M}_p)$.
\end{proof}

\begin{remark} \normalfont
\label{rem-type}
By \cite[Theorem 5.6]{Xu06b}, the von Neumann algebra $\cal{M}_p$ of Theorem \ref{th-main} is not semifinite, although the algebra $\cal{N}$ is semifinite. Each truncated model lives in the finite von Neumann algebra $(\cal{A},\tau_{\epsi_j})$, and for a fixed $j$, the family $(y_{j,k})_{k \geq 1}$ cannot span a completely isomorphic copy of $\OH$ in $\L^p(\cal{N})$ for the same reason. The convergence in Lemma \ref{lemma-yjk} holds for each fixed matrix level $m$ and each fixed $n$, and we do not claim convergence uniform in $m$ on the unit balls of $\S^p_m(\OH_n)$.
\end{remark}

\paragraph{Scope of the estimates}
\begin{center}
\begin{tabular}{@{}p{.37\linewidth}p{.56\linewidth}@{}}
\hline
Result & Assumptions for $1 < p < 2$\\
\hline
Theorem \ref{th-norm-Sp-OH} (2) & Full left and right supports, $\gamma > 0$.\\
Proposition \ref{prop-bulk} & Regular tuple, $\omega_x(\epsi,s) \leq \tfrac{1-\delta}{2}$.\\
Corollary \ref{cor-singular} & Arbitrary fixed tuple. The remainder may depend on $p$ and $x$.\\
Theorem \ref{th-main} & One free ultrafilter. Interpolation is used only in the $\sigma$-finite corner.\\
\hline
\end{tabular}
\end{center}

\paragraph{AI statement}
The author acknowledge having used a calculator.

\end{document}